\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage{enumitem,xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Fixed-order particle marginals do not determine the Hall conductance},pdfauthor={Yan Ru Pei},pdfkeywords={Hall conductance, many-body Chern number, reduced density matrices, interacting fermions, Chern insulators}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\expect}[1]{\langle #1\rangle}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\title{Fixed-order particle marginals do not determine\\the Hall conductance}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{November 18, 2026}
\begin{document}
\maketitle
\begin{abstract}
Can the Hall conductance of an interacting insulator be read from all ground-state correlations up to some fixed particle order? For every integer \(k\geq1\), we construct two translation-invariant, nearest-neighbour fermion Hamiltonians on the same square torus. At zero boundary twist their unique ground states have identical particle reduced density matrices through order \(k\), including correlations at arbitrary separations and on all auxiliary orbitals. Their many-body Chern numbers are \(2\) and \(0\). The spectral gap is exactly \(1\) at every charge twist, and their common one-particle density matrix has an occupation gap wider than \(0.40\) about half occupation. The construction reverses the chirality of one of two layers and records each orbital occupation in which member of each auxiliary pair is filled. For \(r\) pairs per orbital, the first distinguishing correlation has particle order \(2r+1\) and involves exactly \(4r+2\) modes. The number of orbitals per cell and the interaction order grow with the prescribed order.
\end{abstract}
\section{Which ground-state correlations see the Hall response?}
A filled band is determined by its one-particle density matrix, the projector onto its occupied orbitals. For an interacting ground state the same matrix records only the expectations \(\expect{a_i^\dagger a_j}\). Measuring every two-particle correlation adds density correlations and pair transfers. One can continue up this hierarchy and ask whether some fixed particle order suffices to determine the quantized Hall conductance.

For each choice of that order we construct a pair of insulators for which the answer is negative. Even the joint probability of \emph{every} occupation pattern is the same in the two systems. Their Hall responses differ because the amplitudes of these patterns have different relative phases. An on-site encoding lets us specify how many fermions must move together before a correlation detects the difference.

Let \(\Lambda_L=(\Z/L\Z)^2\). A mode is one fermionic orbital in a specified cell. For a set \(S\) of modes, the reduced state on \(S\) gives the expectation of every operator generated by \(a_i,a_i^\dagger\) with \(i\in S\). The \(j\)-particle reduced density matrix consists of the entries
\[
 \Gamma^{(j)}_{I,J}=\expect{a_{i_1}^\dagger\cdots a_{i_j}^\dagger
                                      a_{j_j}\cdots a_{j_1}},
 \qquad I=(i_1,\ldots,i_j),\quad J=(j_1,\ldots,j_j).
\]
Each entry uses at most \(2j\) modes. The Hall invariant \(C\) below is the many-body Chern number over the two physical charge twists through the torus \cite{ntw}. It gives the twist-averaged Hall conductance in units of \(e^2/h\).

\newpage
\begin{theorem}\label{thm:main}
For each integer \(r\geq1\) there are two translation-invariant, charge-conserving, nearest-neighbour Hamiltonians on the same \(4(2r+1)\) modes per cell of \(\Lambda_L\). For every \(L\geq3\) they have the following properties.
\begin{enumerate}
\item At every charge twist, each has a unique Fock-space ground state at half filling, with \(2(2r+1)L^2\) particles and spectral gap exactly \(1\).
\item Their many-body Chern numbers are \(2\) and \(0\), respectively.
\item At zero twist, their reduced states on every set of at most \(4r+1\) modes agree and are diagonal in the occupation basis. The modes can be anywhere on the torus and include all species. Consequently \(\Gamma^{(j)}\) agrees entry by entry for \(1\leq j\leq 2r\).
\item Their common zero-twist one-particle density matrix has just two eigenvalues, \((1-m_L)/2\) and \((1+m_L)/2\), with \(m_L>0.40\) and \(\lim_{L\to\infty}m_L\in[0.4802,0.5023]\).
\item At zero twist a \((2r+1)\)-particle matrix entry supported on \(4r+2\) modes distinguishes the states.
\end{enumerate}
\end{theorem}

Taking \(r=\lceil k/2\rceil\) gives equality through any prescribed order \(k\). Already \(r=1\) gives two insulators with the same reduced state on any five modes. A transfer of three fermions on six modes distinguishes them. As the prescribed order increases, each interaction still spans at most two adjacent cells, but it acts on more orbitals. The equality concerns the state at periodic boundary conditions. The Chern number uses the whole twisted family.

\paragraph{Relation to earlier results.}
Pei's one-particle construction gives a state with a gapped one-particle density matrix and an on-site product state with the same matrix and a different Hall conductance \cite[Theorem~3]{pei}. A product state need not match two-site occupation probabilities. We strengthen the consequence of that theorem using a different partner state, obtained by complex conjugating one layer. Conjugation preserves its entire occupation distribution. The construction below extends the on-site gate of \cite[Sec.~2]{pei} to any number of auxiliary pairs.

Particle marginals have been used to distinguish particular quantum Hall states \cite{wangdist}. Related ways of detecting topology include irreducible correlations in regions with holes \cite{liu} and Chern bands formed by bound states of three fermions \cite{wangtrion}. Other methods extract Hall data from a single wave function using swaps and flux operations on spatial regions \cite[Secs.~III--V]{dehghani} or modular flow \cite{fan}. The number of modes in such a region can grow with its size. Theorem~\ref{thm:main} instead fixes the particle order while allowing the measured modes to have arbitrary separation.

\section{Two layers with the same occupation probabilities}\label{sec:layers}
Start with two orbitals in each cell. The one-layer Bloch Hamiltonian is the Qi--Wu--Zhang model \cite{qwz} at mass \(1\),
\begin{equation}
 h(q)=d(q)\cdot\sigma,\qquad
 d(q)=(\sin q_1,\sin q_2,1+\cos q_1+\cos q_2),
 \label{eq:bloch}
\end{equation}
where \(\sigma\) denotes the Pauli matrices. Its real-space Hamiltonian \(H\) contains only on-site terms and nearest-neighbour hoppings. Its energies are \(\pm |d(q)|\), and
\begin{equation}
 |d(q)|^2=1+2(1+\cos q_1)(1+\cos q_2)\geq 1 .
 \label{eq:bandgap}
\end{equation}
The lower band has Chern number of modulus one \cite[Prop.~5(1)]{pei}.

Fix an occupation basis in real space, with layer 1 before layer 2, and let \(K\) conjugate its coefficients. In this basis each annihilation operator is real, including its fermionic signs. Thus \(KHK^{-1}\) conjugates every real-space hopping amplitude. Write \(H_+\) for the member of \(\{H,KHK^{-1}\}\) whose filled band has Chern number \(+1\) in our orientation, and \(H_-=KH_+K^{-1}\). Stack the layers in two ways,
\[
 H^A=H_+^{(1)}+H_+^{(2)},\qquad H^B=H_+^{(1)}+H_-^{(2)}.
\]
At zero twist the half-filled ground states are products on the ordered layers. If a configuration restricts to \(T_1,T_2\) on the two layers, and \(\psi(T)\) is the amplitude for a single \(H_+\) layer, the two amplitudes are
\[
             \psi(T_1)\psi(T_2),\qquad \psi(T_1)\overline{\psi(T_2)}.
\]
This gives the same probability for each configuration and reverses the chirality of the second layer.

\paragraph{Physical charge twists.}
Let \(\theta=(\theta_1,\theta_2)\) be the flux angles. For a bond crossing seam \(\mu\) in the positive direction into cell \(y\), conjugate its local Hamiltonian by \(\ee^{\ii\theta_\mu N_y}\), where \(N_y\) counts \emph{all} modes of \(y\). All other terms retain their zero-twist form. This inserts one phase for each unit of charge transported across the seam. The integer spectrum of \(N_y\) gives a \(2\pi\)-periodic Hamiltonian in each angle. Since \(KN_yK^{-1}=N_y\), the physically twisted conjugate layer satisfies
\begin{equation}
 H_-(\theta)=K H_+(-\theta)K^{-1}.
 \label{eq:anti}
\end{equation}
The twist shifts the one-layer momentum grid by \(\theta/L\) up to the choice of seam orientation. Equation~\eqref{eq:bandgap} holds on every shifted grid. Filling every negative mode gives a unique Fock ground state and a cost of at least \(1\) to add or remove a fermion.

For the ground-state projector \(P(\theta)\), use the convention
\[
 C=\frac{\ii}{2\pi}\int_{[0,2\pi]^2}
     \Tr\bigl(P[\partial_{\theta_1}P,\partial_{\theta_2}P]\bigr)\,
                    d\theta_1\,d\theta_2 .
\]
For a filled band this integer equals the band Chern number at each \(L\) under consideration \cite{ntw,pei}. For example, in a uniform gauge the determinant curvature is the sum over the shifted momenta of the band curvature divided by \(L^2\). Integrating over the twist square sweeps each momentum through one grid cell and the cells tile the Brillouin zone. In \eqref{eq:anti} the two derivative signs cancel. Antiunitarity conjugates the purely imaginary trace and changes its sign. Finally the determinant lines of independent layers tensor together, so their Chern numbers add. The stacks therefore have Chern numbers \(2\) and \(0\).

\section{An on-site encoding of the occupation law}\label{sec:encoding}
Each system orbital \(j\) receives \(r\) pairs of auxiliary modes in the same cell. Let \(b_{jp1},b_{jp2}\) annihilate the two fermionic modes of pair \(p\) at \(j\), and put
\[
 n_j=c_j^\dagger c_j,\qquad
 h_{jp}=b_{jp1}^\dagger b_{jp2}+b_{jp2}^\dagger b_{jp1},\qquad
 U=\prod_j \exp\!\left(-\frac{\ii\pi}{2} n_j\sum_{p=1}^r h_{jp}\right).
\]
This is the occupation-controlled rotation of \cite[Sec.~2, Eq.~(3)]{pei}, repeated on independent pairs. Each factor preserves the charge of its cell. The factors commute since they are even and use disjoint modes. Initially each auxiliary pair has occupation \(10\) (first mode occupied). Denote this product state by \(A_0\). It is the unique Fock ground state of
\[
 H_{\mathrm{aux}}=\sum_{j,p}
    (b_{jp2}^\dagger b_{jp2}-b_{jp1}^\dagger b_{jp1}).
\]
A pair has energies \(-1,0,0,1\); emptying its first mode costs exactly \(1\).

Let \(D\Psi=U(\Psi\wedge A_0)\). Order the auxiliary modes after the system modes, with the partners of each pair adjacent. For a fixed system configuration \(n\), the two local occupation words, displayed as system bit followed by its auxiliary pairs, are
\[
       0\ \longmapsto\ 0\, (10)^r,\qquad
       1\ \longmapsto\ 1\, (01)^r.
\]
When \(n_j=1\) the rotation sends each occupied first partner to \(-\ii\) times the second partner. The creation operator is replaced in place, so pair adjacency gives no reordering sign. A configuration \(n\) with \(N\) system particles acquires the phase \((-\ii)^{rN}\). Thus for any \(N\)-particle input \(\Psi=\sum_n\psi(n)\ket n\),
\begin{equation}
 D\Psi=(-\ii)^{rN}\sum_n\psi(n)\ket{T(n)},
 \label{eq:encoded}
\end{equation}
where \(T(n)\) is the set of occupied physical modes in the encoded word.

\begin{lemma}\label{lem:distance}
Let two system states have fixed particle number \(N\) and the same occupation probabilities. After applying \(D\), their reduced states agree on every set of at most \(4r+1\) modes. Each such reduced state is diagonal in the mode occupation basis.
\end{lemma}
\begin{proof}
Two distinct configurations \(n,m\) of the same charge differ at least at the departure and arrival modes of a particle transfer. Each differing system bit changes itself and both modes of every attached pair, so
\[
        |T(n)\mathbin{\triangle}T(m)|=(2r+1)|n\mathbin{\triangle}m|
                \ \geq\ 4r+2 .
\]
An operator \(O\) generated by modes in \(S\) can connect two occupation words only if they agree outside \(S\). This follows for each creation and annihilation operator separately and hence for their polynomials. If \(|S|\leq4r+1\), equation~\eqref{eq:encoded} gives
\[
 \expect{O}_{D\Psi}=\sum_n|\psi(n)|^2\,\bra{T(n)}O\ket{T(n)} .
\]
This is a mixture of restrictions of occupation states. Each restriction is diagonal: ordering the modes of \(S\) first changes a global occupation vector only by a sign, and its reduced state is the occupation vector on \(S\). The weights are common to the two inputs.
\end{proof}

\paragraph{The Hamiltonians.}
Take \(H_r^a=U(H^a+H_{\mathrm{aux}})U^\dagger\), \(a=A,B\). The gates in a cell meet only bonds incident to it, so the dressed Hamiltonians retain the nearest-neighbour range. Their factors repeat identically in every cell and commute with the total charge. Moreover the dressing commutes with each seam conjugation, since \([U,N_y]=0\) for every \(y\) \cite[Lemma~2]{pei}. It follows bond by bond that
\[
     H_r^a(\theta)=U\bigl(H^a(\theta)+H_{\mathrm{aux}}\bigr)U^\dagger .
\]
The auxiliary state is twist independent and the unitary is constant over the twist torus. Both operations preserve the Chern number. The system excitation cost is at least \(1\) and the auxiliary cost is exactly \(1\). Hence the full Fock gap is \(1\), including twists at which no allowed system momentum attains the minimum in \eqref{eq:bandgap}. The unique ground state has \(2L^2\) system particles before dressing and \(4rL^2\) auxiliary particles, and \(U\) conserves their sum. Applying Lemma~\ref{lem:distance} to the equal laws in Section~\ref{sec:layers} proves parts 1--3 of Theorem~\ref{thm:main}.

\section{The first correlation that distinguishes the states}\label{sec:witness}
A coherence already present in the second layer survives the encoding, and the distance bound tells us how to measure it. Take \(i\) to be orbital 1 in cell \(x+e_1\) of layer 2, and \(j\) orbital 2 in cell \(x\) of that layer. The lower-band projector of \eqref{eq:bloch} is
\(\tfrac12(1-\widehat d(q)\cdot\sigma)\), where \(\widehat d=d/|d|\). At periodic boundary conditions the \(\sin q_2\) term in this matrix element sums to zero by oddness in \(q_2\). The \(\cos q_1\sin q_1\) term likewise vanishes. The remaining term gives
\begin{equation}
  \expect{c_i^\dagger c_j}_{+}=
         \pm\frac{\ii}{2L^2}\sum_{q}\frac{\sin^2 q_1}{|d(q)|},
  \qquad q\in(2\pi/L)\{0,\ldots,L-1\}^2 .
  \label{eq:witness}
\end{equation}
The sign depends on the layer and Fourier conventions. For \(L\geq3\) the sum is positive, so conjugating the layer reverses this expectation.

For the encoded states, transfer the system particle and flip each pair at its departure and arrival orbitals. The observable matrix element is the expectation of
\[
 W=c_i^\dagger c_j\,
       \prod_{p=1}^{r} b_{ip2}^\dagger b_{ip1}\,
       \prod_{p=1}^{r} b_{jp1}^\dagger b_{jp2}.
\]
On an encoded configuration with \(n_j=1,n_i=0\), \(W\) makes the encoded word for \(n-j+i\). Each auxiliary bilinear acts within an adjacent pair and is even. Its matrix element between the two one-fermion pair states is \(+1\). The resulting sign is just that of the system hop. On all other encoded words \(W\) vanishes. The phase in \eqref{eq:encoded} is constant at fixed \(N\), hence
\(D^\dagger W D=c_i^\dagger c_j\) on that sector. Equation~\eqref{eq:witness} gives opposite nonzero expectations. Normal ordering \(W\) produces a single \((2r+1)\)-particle matrix entry up to an overall sign. Its support consists of \(4r+2\) distinct modes. This proves part 5 and attains both thresholds in part 3.

\paragraph{Interaction order.}
A number-conserving Hamiltonian of body order at most \(k\) has an energy expectation fixed by the particle marginals through order \(k\). If its ground state is unique, any state with those same marginals must coincide with it, by the variational principle. The dressed Hamiltonians evade this constraint while retaining their spatial range. To see the cost in interaction order, write \(E_i=\prod_{p=1}^r\exp(-\ii\pi h_{ip}/2)\). A hop between distinct orbitals becomes \(c_i^\dagger c_j E_i E_j^\dagger\). On the sector with one fermion in every pair, each exponential acts as a phase times a swap, giving body order \(2r+1\). On the full Fock space \(h^3=h\) for one pair, and
\[
 \exp(-\ii\pi h/2)=1-h^2-\ii h,\qquad
 h^2=n_1+n_2-2n_1n_2 .
\]
The two densities in the highest-order term occur for each of the \(2r\) pairs touched by a hop. The full Fock-space order of the dressed hop is therefore \(4r+1\).

\appendix
\section{The occupation gap on every finite torus}\label{app:gap}
Lemma~\ref{lem:distance} makes the one-particle density matrix diagonal. Its diagonal follows from the lower-band projector: the two system orbitals have mean occupations \((1\mp m_L)/2\), with
\begin{equation}
 m_L=\frac1{L^2}\sum_q f(q),\qquad
 f(q)=\frac{1+\cos q_1+\cos q_2}
           {\sqrt{1+2(1+\cos q_1)(1+\cos q_2)}} .
 \label{eq:m}
\end{equation}
Real-space conjugation preserves these occupations. For a system orbital of mean occupation \(p\), its auxiliary partners have occupations \(1-p\) and \(p\). Thus \(m_L\) is the \emph{full width} between the two occupation eigenvalues, centred at \(1/2\).

Let \(\bar m\) be the Brillouin-zone average of \(f=\widehat d_z\). The interval calculation in \cite[Prop.~5(2) and App.~E]{pei} gives \(\bar m\in[0.4802,0.5023]\). For a finite-volume estimate, the vector \(\partial_\mu\widehat d\) is the projection of \(\partial_\mu d\) onto \(\widehat d^\perp\), divided by \(|d|\). Since \(|\partial_\mu d|=1\) and \(|d|\geq1\), each \(|\partial_\mu f|\leq1\). Average \(f\) over the square of side \(s=2\pi/L\) centred at each grid point. The mean absolute displacement along each coordinate is \(s/4\), hence
\[
        |m_L-\bar m|\leq s/2=\pi/L .
\]
In particular \(m_L\geq0.4802-\pi/40>0.4016\) for all \(L\geq40\).

For the remaining sizes, direct interval evaluation of \eqref{eq:m} gives \(0.4896\leq m_L\leq0.4961\) for \(3\leq L\leq39\). The following complete Python calculation uses the interval context of \texttt{mpmath} 1.3.0 at 30 decimal digits. It compares interval endpoints via interval inequalities, using decimal strings for the outer bounds.
\begin{quote}\small
\begin{verbatim}
from mpmath import iv
iv.dps = 30
for L in range(3, 40):
    cosines = [iv.cos(2 * iv.pi * n / L) for n in range(L)]
    total = iv.mpf(0)
    for u in cosines:
        for v in cosines:
            total += (1 + u + v) / iv.sqrt(1 + 2*(1+u)*(1+v))
    mean = total / (L*L)
    assert iv.mpf("0.4896") < mean and mean < iv.mpf("0.4961")
\end{verbatim}
\end{quote}
Together the two size ranges give \(m_L>0.40\) for every \(L\geq3\) and \(m_L\to\bar m\). This proves part 4 of Theorem~\ref{thm:main}.

\end{document}